\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1.12in,top=1.02in,bottom=1.03in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{hyperref}
\definecolor{pine}{HTML}{005950}
\definecolor{umber}{HTML}{904313}
\definecolor{lake}{HTML}{164F86}
\hypersetup{colorlinks=true,linkcolor=pine,citecolor=pine,urlcolor=lake,
  pdfauthor={Mark Steere},pdftitle={A reduction from directed Geography to planar Node Kayles},
  pdfpagemode=UseNone,pdfpagelayout=OneColumn,pdfstartview=FitH}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\DeclareMathOperator{\sg}{sg}
\DeclareMathOperator{\mex}{mex}
\newcommand{\xor}{\mathbin{\oplus}}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\tikzset{
  act/.style={circle,draw=pine,very thick,fill=pine!6,inner sep=1pt,
             minimum size=21pt,font=\sffamily\bfseries},
  geo/.style={circle,draw,thick,fill=white,inner sep=1pt,minimum size=19pt},
  path4/.style={rectangle,rounded corners=2pt,draw=umber,thick,fill=umber!7,
                text=umber,font=\bfseries\sffamily,minimum width=24pt,minimum height=17pt},
  path8/.style={path4,fill=lake!7,draw=lake,text=lake},
  attach/.style={thick,dashed,draw=black!75},
  tag/.style={font=\footnotesize\sffamily}}
\title{\vspace{-3em}\textbf{A reduction from directed Geography\\to planar Node Kayles}}
\author{Mark Steere (with AI assistance)}
\date{20 December 2026 \enspace\textperiodcentered\enspace Version 1.6}
\begin{document}
\maketitle

\begin{abstract}
In impartial Node Kayles, a move deletes a vertex and all its neighbors, and the last player to move wins. We show that deciding the winner is PSPACE-complete even on connected planar graphs that are 3-degenerate and have maximum degree at most 311. We give a linear-size reduction from a restricted form of directed vertex Geography that preserves the Sprague--Grundy value. Each arc becomes a playable vertex. Paths on 13 and 68 vertices control the effect of playing an arc prematurely. When such a move opens a second line of play, a reply on one path closes it and restores the original game value. A Lean~4 formalization of all seven numbered results, with every statement proved, is registered in the Lax archive.
\end{abstract}

\section{Introduction}
In Node Kayles either player can select any remaining vertex of an undirected graph and delete its closed neighborhood. The player faced with the empty graph loses. Schaefer~\cite{schaefer} proved PSPACE-completeness on unrestricted graphs.

Seo, Simon, and Stucky~\cite[Remark 0.19]{seo} and Bonnet~\cite[p.~2]{bonnet} identify two open cases of Node Kayles, planar graphs and graphs of bounded maximum degree. The following result answers both questions simultaneously.

\begin{theorem}\label{thm:main}
Deciding whether the first player wins impartial Node Kayles is PSPACE-complete on connected planar graphs of maximum degree at most 311 that are also 3-degenerate.
\end{theorem}

Burke et al.~\cite[Section 7]{burke} discuss consequences of planar hardness for distance games. Hanaka, Ono, and Yoshiwatari~\cite{colored} proved PSPACE-completeness of \emph{Colored Node Kayles} on planar graphs of maximum degree three. Their result does not imply hardness for uncolored Node Kayles. Making every vertex playable by both players can introduce new moves and change the winner. For example, on a single white vertex Black has no legal opening, whereas either player wins moving first on an uncolored vertex.

The planar results of Tennenhouse and Yoshiwatari~\cite{parck} and Burke et al.~\cite{misere} concern partizan \emph{arc} games, in which players select edges of their own color under normal and mis\`ere play, respectively.

Geography has a token and Node Kayles has none. On a route of four successive arcs, Geography forbids playing the third arc first. In our construction each arc becomes a vertex, called an \emph{action}, and every action can be played immediately. A value identity accounts for all departures from the token rule, including moves on the added paths.

\paragraph{Source problem.}
In directed vertex Geography the token starts at an already visited vertex \(s\). A player follows one arc to an unvisited vertex and marks it visited. A player unable to move loses.

\begin{proposition}[Source problem]\label{prop:source}
Deciding the winner of directed vertex Geography is PSPACE-complete on weakly connected planar bipartite digraphs with total degree at most three and indegree and outdegree at most two. No arc enters \(s\), and at least one leaves it. Opposite arcs count separately, with at most one arc per ordered pair. Hardness holds even with just one exit at \(s\).
\end{proposition}

\begingroup
\linespread{0.95}\selectfont
\setlength{\abovedisplayskip}{7pt}
\setlength{\belowdisplayskip}{7pt}
\begin{proof}
We start from the hardness part of the corollary of Lichtenstein and Sipser~\cite[Definition~3, p.~394, and Corollary, p.~396]{ls} for planar bipartite graphs of maximum degree three. In their convention the first turn marks a designated vertex \(s_0\). Koepke~\cite[Section~3, Note~5, and Lemma~6]{koepke} records additional directed degree bounds from the construction. We give a direct reduction from the stated corollary so those bounds need not be inferred from a drawing. The Lax entry \texttt{lax-512824}~\cite{laxgeo} gives a machine-checked proof of the hardness part of the corollary, with degree counted as indegree plus outdegree.

Delete arcs entering \(s_0\), which is already visited when any arc is traversed. Keep only vertices reachable from \(s_0\). Merge duplicate arcs. Every other vertex has a predecessor and thus at most two exits. Each vertex of indegree three is a sink. Split it locally into three leaves of the same color, one per entering arc. Every arrival there still ends play.

If \(s_0\) has three exits to \(c_1\), \(c_2\), and \(c_3\), retain the exit to \(c_1\) and replace the other two by
\[
  s_0\to y_1,\quad y_1\to y_2,\quad y_2\to c_2,\quad y_2\to c_3
\]
with \(y_1,y_2\) fresh. The player choosing \(y_1\) gets to choose \(c_2\) or \(c_3\) after the opponent's forced move to \(y_2\). Both destinations are fresh, and no later move can enter the new branch. This preserves the winner. The fork fits locally in the cyclic order of the old exits, and each replacement has odd length three, preserving bipartiteness.

Finally add a new leaf \(s\) with the single arc \(s\to s_0\) and start with \(s\) already visited. This forced move represents the compulsory first marking exactly, preserving the modified game tree. The old start has at most two exits and now one entrance. The new start automatically has no entrance and one exit. The changes take linear time. Depth-first search uses polynomial space since each turn marks a fresh vertex.
\end{proof}

Weak connectivity connects the actions. Total degree at most three gives the planar drawing in Lemma~\ref{lem:planar}. Outdegree at most two bounds both the restricted game value and the number of attachments of each reply path. Both directed degree bounds enter the estimate of 311. Bipartiteness supplies the two weights. Lemmas~\ref{lem:charge} and~\ref{lem:restricted} use the absence of arcs into \(s\).
\par\endgroup
\vspace{-5pt}

\section{Game values and two paths}\label{sec:paths}
A position \(Y\) that can be reached from \(X\) by one legal move is called an \emph{option} of \(X\). For a finite impartial normal-play position \(X\), write
\[
 \sg(X)=\mex\{\,\sg(Y): Y\text{ is an option of }X\,\},
\]
where \(\mex\) is the least nonnegative integer missing from a set. In particular, the empty position has value zero. Exactly the positions of value zero are losing for the player to move. A positive value always has an option of value zero, while a zero value never does.

We use the Sprague--Grundy sum rule. If a move affects just one of several independent games of values \(a_1,\ldots,a_k\), their combined value is the bitwise exclusive OR \(T=a_1\xor\cdots\xor a_k\). To see this, induct on the maximum number of moves left. The empty case gives zero. By induction the value after any move is the XOR with one \(a_i\) replaced by its option value, which must differ from \(a_i\). Thus no move gives \(T\). For any desired value \(z<T\) of the whole position, the highest bit where \(T\) and \(z\) differ is set in \(T\). Choose \(a_i\) with that bit set. Let \(U\) be the XOR of all the other games, which remain unchanged. We want \(a_i'\xor U=z\). Set
\[
 a_i'=z\xor U=a_i\xor T\xor z .
\]
This flips precisely the bits where \(T\) and \(z\) differ. The highest flip in \(a_i\) is from 1 to 0. Thus \(a_i'<a_i\), and the definition of \(\mex\) guarantees a move to \(a_i'\). This gives the required option of value \(z\).

Let \(p_n=\sg(P_n)\) for a path on \(n\) vertices, with \(p_j=0\) for \(j\le 0\). Playing vertex \(i\), numbered from one end starting at 1, leaves two independent paths, either of which may be empty. Hence for \(n\ge 1\) the option set and value are
\begin{equation}\label{eq:paths}
 Q_n=\{\,p_{i-2}\xor p_{n-i-1}:1\le i\le n\,\},
 \qquad p_n=\mex Q_n .
\end{equation}

\begin{lemma}\label{lem:paths}
The option sets of \(P_{13}\) and \(P_{68}\) are exactly \(\{0,1,2,3\}\) and \(\{0,1,\ldots,7\}\), respectively. Their values are 4 and 8.
\end{lemma}
\begin{proof}
Iteration of~\eqref{eq:paths} gives the following table, with one digit per value.
\begin{center}
\begin{tabular}{@{}ll@{\hspace{2.8em}}ll@{}}
\toprule
Indices & \(p_n\) in order & Indices & \(p_n\) in order\\
\midrule
0--9   & \texttt{0112031103} & 40--49 & \texttt{1103322445}\\
10--19 & \texttt{3224052233} & 50--59 & \texttt{5233011302}\\
20--29 & \texttt{0113021104} & 60--68 & \texttt{110453748}\\
30--39 & \texttt{5274011203} & &\\
\bottomrule
\end{tabular}
\end{center}
For the options of \(P_{13}\) both remaining paths have at most 11 vertices and hence values below 4. For \(P_{68}\) the corresponding bounds are 66 vertices and values below 8. XOR preserves each of these value bounds. Playing vertices \(7,4,1,2\) of \(P_{13}\) realizes \(0,1,2,3\) in order. Playing \(17,6,5,2,3,4,19,1\) of \(P_{68}\) realizes \(0\) through \(7\) in order.
\end{proof}

\section{Construction}\label{sec:construct}
Let \(G\) be a digraph with start vertex \(s\) that satisfies the conditions of Proposition~\ref{prop:source}. Give the two parts of \(G\) the labels 4 and 8 in either order. Write \(h(v)\) for the label of vertex \(v\) and \(\bar h(v)\) for the other label. The output \(N(G,s)\) is a simple undirected graph. A path of \emph{weight} 4 means a fresh copy of \(P_{13}\), and one of weight 8 means a fresh copy of \(P_{68}\). To \emph{attach} a path to a vertex means to join \emph{every} vertex of the path to that vertex. There are no edges between distinct paths.

\paragraph{Actions and conflicts.}
For each arc \(e=(u,v)\) introduce one vertex, also denoted \(e\), called an \emph{action}. An action leaving \(s\) is called a \emph{start action}. Two actions are adjacent exactly when they share a tail or share a head. These edges are called conflicts. Playing an action therefore removes all other choices of exit from its tail and all other choices of entry into its head.

\paragraph{Transition paths.}
At each vertex \(v\), for every pair consisting of an incoming arc and an outgoing arc, attach a path of weight \(h(v)\) to the two corresponding actions. Opposite arcs receive two distinct paths, one at each endpoint.

\paragraph{Reply paths.}
At every \(v\) with both an incoming and an outgoing arc, attach one path of weight \(\bar h(v)\) to all actions leaving \(v\). There are at most two such actions.

\paragraph{Private paths.}
Define the \emph{charge} \(D(e)\) of an action as the XOR of the weights of all intact paths attached to it. Equal weights cancel in pairs. For \(e=(u,v)\), the following counts give the desired initial charge \(D_0(e)\).
\begin{center}
\setlength{\tabcolsep}{10pt}
\begin{tabular}{@{}lccc@{}}
\toprule
Action & Paths of weight \(h(u)\) & Paths of weight \(h(v)\) & \(D_0(e)\)\\
\midrule
\(u=s\)    & Even & Even & \(0\)\\
\(u\ne s\) & Odd  & Even & \(h(u)\)\\
\bottomrule
\end{tabular}
\end{center}
Write \(\deg^-(u)\) for the number of arcs entering \(u\) and \(\deg^+(v)\) for the number leaving \(v\). Before we add private paths, the numbers of attached paths of weights \(h(u)\) and \(h(v)\) are
\[
 \deg^-(u) \qquad\text{and}\qquad \deg^+(v)+\mathbf{1}_{\{\deg^-(u)>0\}},
\]
respectively. The degree terms count transition paths. The indicator adds one if some arc enters \(u\) and zero otherwise. This counts the reply path at \(u\), of weight \(\bar h(u)=h(v)\). For each count of the wrong parity, attach one private path of that weight to \(e\) alone.

In Figure~\ref{fig:branch}(a), two arcs enter \(u\) and two leave \(v\). Before we add private paths, two paths of weight 4 and three of weight 8 are attached to \(e\). Adding one private path of each weight brings the counts to three and four, respectively, as shown in Figure~\ref{fig:branch}(b).

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,
  panel/.style={anchor=west,font=\small\sffamily\bfseries,text=pine,inner sep=0pt}]
\node[panel] at (0,0) {(a) Geography};
\node[geo] (u) at (159,-33) {\(u\)};
\node[geo] (v) at (267,-33) {\(v\)};
\node[tag,below=2pt of u] {\(h(u)=4\)};
\node[tag,below=2pt of v] {\(h(v)=8\)};
\draw[-{Stealth[length=2.2mm]},thick] (u)--node[above,tag]{\(e\)}(v);
\foreach \i/\yy/\side in {1/-10/above,2/-56/below}{
  \node[geo,minimum size=13pt] (l\i) at (76,\yy) {};
  \node[geo,minimum size=13pt] (r\i) at (350,\yy) {};
  \draw[-{Stealth[length=2.2mm]},thick] (l\i)--node[tag,\side]{\(r_{\i}\)}(u);
  \draw[-{Stealth[length=2.2mm]},thick] (v)--node[tag,\side]{\(f_{\i}\)}(r\i);}
\draw[black!20] (0,-77)--(428,-77);
\node[panel] at (0,-92) {(b) Node Kayles};
\begin{scope}[shift={(0,-160)}]
\node[act] (E) at (213,0) {\(e\)};
\foreach \i/\yy/\yt/\side in {1/45/28/above,2/-45/-28/below}{
  \node[act] (P\i) at (63,\yy) {\(r_{\i}\)};
  \node[act] (F\i) at (349,\yy) {\(f_{\i}\)};
  \node[path4] (L\i) at (130,\yt) {4};
  \node[path8] (R\i) at (290,\yt) {8};
  \node[tag,\side=2pt of L\i] {Transition};
  \node[tag,\side=2pt of R\i] {Transition};
  \draw[attach] (P\i)--(L\i)--(E);
  \draw[attach] (E)--(R\i)--(F\i);}
\draw[thick] (P1)--node[left=3pt,tag]{Conflict}(P2);
\draw[thick] (F1)--node[left=3pt,tag]{Conflict}(F2);
\node[path8] (Ureply) at (213,44) {8};
\node[tag,above=2pt of Ureply] {Reply at \(u\)};
\node[path4] (Vreply) at (395,0) {4};
\node[tag,right=2pt of Vreply,align=center] {Reply\\at \(v\)};
\draw[attach] (E)--(Ureply);
\draw[attach] (F1)--(Vreply)--(F2);
\foreach \w/\xx in {4/185,8/241}{
  \node[path\w] (priv\w) at (\xx,-46) {\w};
  \node[tag,below=2pt of priv\w] {Private};
  \draw[attach] (E)--(priv\w);}
\end{scope}
\end{tikzpicture}
\caption{(a) Five arcs at \(u\) and \(v\). (b) Solid edges mark conflicts. Boxes give path weights. A dashed segment joins an action to every vertex of a path. Seven paths are attached to \(e\). The reply path at \(v\) is attached only to \(f_1\) and \(f_2\). Paths depending on the far ends of \(r_1,r_2,f_1,f_2\) are omitted.}\label{fig:branch}
\end{figure}

\paragraph{Balancing and connectivity.}
Write \(B\) for the XOR of the weights of \emph{all} intact paths, counting each path once regardless of its number of attachments. Let \(b\) be this total before balancing. If \(b\ne0\), introduce one vertex \(d\), join it to one action leaving \(s\), and for each set bit of \(b\) attach a path of that weight to \(d\) alone. If \(b=0\), add nothing. We now have \(B=0\). The vertex \(d\), when present, represents no arc. This completes the construction.

\section{Tracking the token}\label{sec:token}
Consider any history of Node Kayles on \(N(G,s)\). Playing an action erases each attached path in full. Playing a vertex of an intact path is called a \emph{cut}. A cut erases all surviving attachments of the path, so the remaining fragments of that path have no neighbors outside the fragments. Put these fragments aside as independent games. Call the rest of the board the \emph{core} \(K\). A path that loses all its attachments without itself being played or erased remains intact and still counts in both \(K\) and \(B\). Subsequent moves in detached fragments have no effect on the core.

Record in \(R\) just the arcs whose actions were actually played. An action erased as a neighbor never enters \(R\). Let \(I(u)\) equal 1 if \(u=s\) or an arc in \(R\) enters \(u\), and 0 otherwise. Let \(O(v)\) equal 1 if an arc in \(R\) leaves \(v\), and 0 otherwise.

\begin{lemma}\label{lem:charge}
Every surviving action \(e=(u,v)\) has charge
\begin{equation}\label{eq:charge}
 D(e)=\bigl(1-I(u)\bigr)h(u)\xor O(v)h(v).
\end{equation}
\end{lemma}
\begin{proof}
Initially~\eqref{eq:charge} gives \(D_0(e)\). A cut inside any path attached to \(e\) deletes \(e\), so it suffices to list how such a path can disappear while \(e\) survives.
\begin{enumerate}
\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
\item A transition path at \(u\) disappears only upon playing its other action, an arc entering \(u\). This removes weight \(h(u)\).
\item A transition path at \(v\) disappears only upon playing its other action, an arc leaving \(v\). This removes weight \(h(v)\).
\item The reply path at \(u\), if present, cannot disappear. Playing another exit from \(u\) would delete \(e\) by a tail conflict.
\item A private path of \(e\) has no other attachment and cannot disappear.
\end{enumerate}
A head conflict allows at most one arrival at \(u\), and a tail conflict allows at most one departure from \(v\). No arc enters \(s\). If one reverse arc triggers both events, the two distinct transition paths both disappear. Choosing \(d\) removes only balancing paths and possibly a start action. These observations give~\eqref{eq:charge}.
\end{proof}

Call a surviving action \(e=(u,v)\) \emph{supported} when \(I(u)=1\). Call the history \emph{admissible} if the currently supported actions have at most one distinct tail. This is a condition on the present \(K,R\), even if earlier stages failed it.

Define a restricted game on \(K,R\) in which the only moves are actions of charge zero. Apply the ordinary deletions, add the chosen arc to \(R\), and repeat. Write \(g=g(K,R)\) for its Grundy value. This restriction is an aid to the proof. It imposes no rule on the players of Node Kayles.

\newpage
\begin{lemma}\label{lem:restricted}
A charge-zero move preserves admissibility from any admissible history. On such histories \(g\le 2\). From the initial position the restricted game has exactly the Geography game tree.
\end{lemma}
\begin{proof}
The two labels differ, so~\eqref{eq:charge} gives \(D(e)=0\) exactly when \(I(u)=1\) and \(O(v)=0\). Playing \(e\) clears every action leaving \(u\). The only new support can be at \(v\). This proves preservation. There are at most two actions leaving a single tail, so the option set has at most two elements and \(g\le2\).

Initially only actions out of \(s\) are supported. Following a Geography route, every departure removes all alternatives at the old token vertex, and every arrival removes all other arcs entering the destination. No arc enters \(s\). Hence an exit from the current token vertex to a previously visited vertex is absent. Conversely, an exit to a fresh vertex has lost neither a tail conflict nor a head conflict, and no path has been played. Its charge is zero. Induction on the route gives the claimed correspondence.
\end{proof}

\section{The value identity}\label{sec:identity}
\begin{proposition}\label{prop:identity}
For every currently admissible history,
\begin{equation}\label{eq:main}
 \sg(K)=B\xor g(K,R).
\end{equation}
\end{proposition}
\begin{proof}
We use strong induction over reachable admissible pairs \((K,R)\), ordered by the number of vertices of \(K\). The core determines \(\sg(K)\), \(B\), the charges, and \(g\). We use \(R\) to check admissibility. The empty core gives zero on both sides.

For a nonempty core let \(F=B\xor g\). Since \(B\in\{0,4,8,12\}\) and \(g\le2\) by Lemma~\ref{lem:restricted}, we have \(F=B+g\). We must show that the options of \(K\) supply every smaller value and miss \(F\).

\paragraph{Cuts on one path.}
We will use the same calculation for a move in \(K\) and for a reply to an action. In~\eqref{eq:pathoption} and the table, \(M\) denotes the path total immediately before the cut. Every cut on a given intact path of weight \(H\) deletes the same surviving attachments and leaves the same core, with total \(M\xor H\). Suppose the resulting history is admissible and this core is smaller than \(K\). Write \(g'\) for its restricted value and \(q\) for the combined value of the detached fragments. By induction, the sum rule, and Lemma~\ref{lem:paths}, the possible values after the cut are exactly
\begin{equation}\label{eq:pathoption}
 (M\xor H)\xor g'\xor q,\qquad 0\le q<H.
\end{equation}
\noindent\begin{minipage}{\linewidth}
Since \(g'\le2<H\) and \(H\) is a power of two, XOR with \(g'\) merely permutes the possible values of \(q\). The cuts therefore vary all bits below \(H\) and keep the higher bits of \(M\xor H\) fixed. The middle columns below give the resulting intervals whenever the indicated path exists.
\begin{center}
\setlength{\tabcolsep}{12pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}cccc@{}}
\toprule
\(M\) & Cut a path of weight 4 & Cut a path of weight 8 & \(M\) through \(M+3\)\\
\midrule
 0 & 4--7   & 8--15 & 0--3\\
 4 & 0--3   & 8--15 & 4--7\\
 8 & 12--15 & 0--7  & 8--11\\
12 & 8--11  & 0--7  & 12--15\\
\bottomrule
\end{tabular}
\end{center}
\end{minipage}

\paragraph{Cuts in \(K\).}
A cut adds no arc to \(R\) and creates no support, so it preserves admissibility. Use the row \(M=B\). Neither cut column meets the last column, which contains \(F\). Every bit set in \(B\) guarantees an intact path of that weight. In each row the guaranteed cuts cover every value below \(B\). For example, when \(B=12\), both weights occur. The cuts on a path of weight 8 give 0 through 7, and those on a path of weight 4 give 8 through 11.

\paragraph{Other moves preserving admissibility.}
Playing an action \(e\) changes the path total to \(B\xor D(e)\). If it deletes \(d\) as a neighbor, the balancing paths remain intact. By Lemma~\ref{lem:restricted}, every charge-zero action preserves admissibility. Such an action leaves \(B\) unchanged. By induction the resulting core has value \(B+g'\), where \(g'\) is the corresponding restricted option value. By the definition of \(\mex\), these moves supply every value from \(B\) through \(F-1\) and miss \(F\).

An action of nonzero charge changes \(B\) to a different multiple of four. So does playing \(d\), since its balancing paths are intact while it survives and their total is \(b\ne0\). Playing \(d\) creates no support. Whenever the resulting history is admissible, induction puts the value of the resulting core outside the original interval from \(B\) through \(B+3\).

\paragraph{A second supported tail.}
Suppose playing \(e=(u,v)\) leaves an inadmissible history. Of the support indicators, only \(I(v)\) can change. Hence an old supported action survives and a newly supported action leaves \(v\). Before the move we had \(I(u)=0\), since otherwise \(u\) was the only supported tail and playing \(e\) cleared all its exits. Also \(O(v)=0\), since a previous departure from \(v\) would have erased every exit there. Lemma~\ref{lem:charge} gives \(D(e)=h(u)\).

The arc \(e\) enters \(v\) and an exit survives, so \(v\) has a reply path. It is intact, since playing on it or choosing any exit from \(v\) would have erased all those exits. By bipartiteness its weight is \(H=\bar h(v)=h(u)\). Cutting it clears the new group of supported actions and restores admissibility.

The action changed the original total \(B\) to \(B\xor H\). The reply restores \(B\). Thus we read the row \(M=B\xor H\) and the column for weight \(H\). This interval contains every value from \(B\) through \(B+3\), including \(F\). The position immediately after \(e\) therefore has an option of value \(F\) and cannot itself have value \(F\). Here induction applies only after the reply.

This exhausts the moves and proves~\eqref{eq:main}.
\end{proof}

Initially the history is admissible, every path is intact, and \(B=0\). Lemma~\ref{lem:restricted} and Proposition~\ref{prop:identity} give
\[
 \sg\bigl(N(G,s)\bigr)=\sg\bigl(\text{directed vertex Geography on }(G,s)\bigr).
\]

\section{An early move and its reply}\label{sec:example}
Consider the four-arc route in Figure~\ref{fig:line}(a). Its Geography value is zero because every play lasts exactly four moves. The actions in route order are \(e_1,e_2,e_3,e_4\). The four paths of each weight give initial total \(B=0\). The graph has \(4+4(13)+4(68)=328\) vertices.

The initial charges in order are \(0,8,4,8\). Suppose the first player chooses \(e_3\). This deletes the two adjacent transition paths and the reply path attached to \(e_3\), changing \(B\) by \(4\xor8\xor8=4\). In Figure~\ref{fig:line}(b), the surviving charges are \(0,12,0\) at \(e_1,e_2,e_4\). Now \(s\) and \(w\) both have supported actions.

\newpage
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,
 panel/.style={anchor=west,font=\small\sffamily\bfseries,text=pine,inner sep=0pt},
 total/.style={anchor=east,font=\small,inner sep=0pt},
 charge/.style={tag,text=pine,inner sep=1pt},
 tinyvertex/.style={circle,draw=pine,fill=white,thick,inner sep=0pt,minimum size=4.8pt}]
\node[panel] at (0,0) {(a) Geography and the initial position};
\node[total] at (438,0) {\(B=0\)};
\foreach \i/\name/\wt in {0/s/4,1/u/8,2/v/4,3/w/8,4/t/4}{
  \node[geo] (v\i) at (45+80*\i,-25) {\(\name\)};
  \node[tag,below=1pt of v\i] {\wt};}
\foreach \i/\j/\lab in {0/1/1,1/2/2,2/3/3,3/4/4}{
  \draw[-{Stealth[length=2.2mm]},thick] (v\i)--node[above,tag]{\(e_{\lab}\)}(v\j);}
\foreach \id/\val/\wt/\kind in {1/0/8/Private,2/8/4/Reply,3/4/8/Reply,4/8/4/Reply}{
  \node[act] (a\id) at (5+80*\id,-80) {\(e_{\id}\)};
  \node[charge,above=2pt of a\id] {\(D=\val\)};
  \node[path\wt,below=12pt of a\id] (q\id) {\wt};
  \draw[attach] (a\id)--(q\id);
  \node[tag,below=1pt of q\id] {\kind};}
\foreach \i/\j/\wt in {1/2/8,2/3/4,3/4/8}{
  \node[path\wt] (t\i) at (45+80*\i,-80) {\wt};
  \draw[attach] (a\i)--(t\i)--(a\j);}
\node[path4] (solo) at (393,-80) {4};
\draw[attach] (a4)--(solo);
\node[tag,below=1pt of solo] {Private};
\draw[black!22] (0,-138)--(438,-138);
\draw[black!22] (219,-148)--(219,-248);
\begin{scope}[shift={(0,-154)}]
\node[panel] at (0,0) {(b) After \(e_3\)};
\node[total] at (205,0) {\(B=4\)};
\node[panel] at (233,0) {(c) After the reply};
\node[total] at (438,0) {\(B=0\)};
\foreach \p/\d in {b/0,c/233}{
  \begin{scope}[xshift=\d pt]
  \foreach \id/\xx/\val/\wt/\kind in {1/19/0/8/Private,2/93/12/4/Reply}{
    \node[act] (\p\id) at (\xx,-40) {\(e_{\id}\)};
    \node[charge,above=2pt of \p\id] {\(D=\val\)};
    \node[path\wt,below=12pt of \p\id] (q\p\id) {\wt};
    \draw[attach] (\p\id)--(q\p\id);
    \node[tag,below=1pt of q\p\id] {\kind};}
  \node[path8] (t\p) at (56,-40) {8};
  \draw[attach] (\p1)--(t\p)--(\p2);
  \end{scope}}
\node[act] (b4) at (147,-40) {\(e_4\)};
\node[charge,above=2pt of b4] {\(D=0\)};
\node[path4,below=12pt of b4] (qb4) {4};
\draw[attach] (b4)--(qb4);
\node[tag,below=1pt of qb4] {Reply};
\node[path4] (priv) at (192,-40) {4};
\draw[attach] (b4)--(priv);
\node[tag,below=1pt of priv] {Private};
\node[path4] at (396,-27) {4};
\node[tag] at (396,-44) {Intact, unattached};
\draw[black!22] (356,-55)--(436,-55);
\node[tag] at (396,-66) {Detached fragments};
\foreach \n/\yy in {2/-78,8/-91}{
  \node[tag,anchor=east,inner sep=1pt] at (372,\yy) {\(P_{\n}\)};
  \draw[thick] (378,\yy)--({378+7.5*(\n-1)},\yy);
  \foreach \i in {1,...,\n}{\node[tinyvertex] at ({378+7.5*(\i-1)},\yy) {};}}
\end{scope}
\end{tikzpicture}
\caption{(a) The four-arc route and its Node Kayles graph. (b) The position after the early move \(e_3\). (c) The position after cutting the reply path of \(e_4\) at vertex 4. Each \(D\) gives the charge of its action. Boxes denote intact paths, including the unattached private path in (c). The boxes between actions are transition paths, labeled only by weight. Only the two detached fragments \(P_2\) and \(P_8\) are set aside.}\label{fig:line}
\end{figure}

The second player takes vertex 4 of the reply path attached to \(e_4\). This removes \(e_4\) and returns \(B\) to zero. As Figure~\ref{fig:line}(c) shows, the private path of \(e_4\) remains intact. On the played path, removing vertices 3 through 5 leaves paths of orders 2 and 8, with combined value \(p_2\xor p_8=1\xor0=1\).

Only \(e_1\) has zero charge. Playing it changes the charge at \(e_2\) from 12 to 4. Thus the restricted game after the reply lasts exactly one move and has value 1. The core has value \(0\xor1=1\) by Proposition~\ref{prop:identity}. Together with the fragments it has value \(1\xor1=0\), giving the second player a winning reply.

\section{Structure of the graph and complexity}\label{sec:structure}
\paragraph{Connectivity and size.}
Every pair of arcs incident at a common vertex is linked by a conflict or a transition path. Weak connectivity of the source therefore connects all actions. Every path attaches directly to an action or through \(d\). Each source vertex is incident with at most three arcs, and each added path has at most 68 vertices. Both the vertex and edge counts of the output are linear in the input size. The construction takes linear time with adjacency lists.

For example, if one arc enters a vertex \(v\) and two leave it, the three pairs of incident arcs determine three links. Each incoming--outgoing link carries a transition path. The third link must accommodate both a conflict edge and a reply path. The following lemma shows why all such replacements can be made simultaneously.

\newpage
\begin{lemma}[Planarity]\label{lem:planar}
The graph \(N(G,s)\) is planar.
\end{lemma}
\begin{proof}
\emph{Step 1. Draw the graph of incident arcs.}
Forget directions in a plane drawing of \(G\), keeping opposite arcs as parallel edges. Use the multigraph version of its line graph \(L\), with one vertex per arc and one link per pair of arcs at each shared endpoint. Opposite arcs thus have two links. To see that \(L\) is planar, replace each source vertex by one point on each incident edge inside a small disk. Join the points in that disk by a complete graph, respecting their cyclic order. There are at most three points, so this draws a single point, an edge, or a triangle without crossings. The portions of the original edges between disks now form a matching. Contract each of these edges. Contraction preserves planarity and produces precisely \(L\).

\smallskip
\noindent\emph{Step 2. Replace the links.}
At each source vertex replace a link for an entering and a leaving arc by their transition path with its two attachments. A link for two entrances or two exits becomes their conflict edge. When two exits share a reply path, add it with its two attachments in parallel with their conflict edge.

For a path \(x_1,\ldots,x_n\) attached to both \(e\) and \(f\), draw the two-edge routes \(e,x_i,f\) in order, and join consecutive \(x_i\)'s in the intervening faces (Figure~\ref{fig:strip}). Both terminals lie on the outer face. A conflict edge can run on the boundary. Each replacement fits in a closed disk following its link and meeting the rest only at the terminals. Such disks have disjoint interiors, including for parallel links.

\smallskip
\noindent\emph{Step 3. Attach the remaining pieces.}
A path with one attachment forms a fan with its attachment vertex. A fan is planar with that vertex on the outer face. The table covers all incident arc patterns. The last column counts reply paths with one attachment.
\begin{center}
\small
\begin{tabular}{@{}ccllc@{}}
\toprule
In & Out & Conflict edges & Paths with two attachments & Single reply\\
\midrule
0 & 1 & None & None & 0\\
0 & 2 & Exits & None & 0\\
1 & 0 & None & None & 0\\
2 & 0 & Entrances & None & 0\\
1 & 1 & None & One transition & 1\\
2 & 1 & Entrances & Two transitions & 1\\
1 & 2 & Exits & Two transitions and one reply & 0\\
\bottomrule
\end{tabular}
\end{center}
The first two rows cover the possible starts. The single replies and all private paths meet the rest only at their attachment vertex. The edge to \(d\), together with the balancing fans at \(d\), likewise meets the rest only at one start action. Gluing planar graphs at a single vertex preserves planarity, which accounts for every remaining edge.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt]
\node[act](e) at (0,0){\(e\)};
\node[act](f) at (230,0){\(f\)};
\foreach \i in {1,...,5}{
  \coordinate (x\i) at (115,{18*(3-\i)});
  \draw[black!65,thick](e)--(x\i)--(f);}
\draw[pine,very thick](x1)--(x5);
\foreach \i in {1,...,5}{
  \node[circle,draw=pine,fill=white,thick,minimum size=10pt,inner sep=0pt] at (x\i){};}
\node[above=5pt of x1]{\(x_1\)};
\node[below=5pt of x5]{\(x_5\)};
\end{tikzpicture}
\caption{A path with two attachments, shown with five vertices for legibility. The drawing works for any length. Both actions lie on the outer face.}\label{fig:strip}
\end{figure}

\newpage
\paragraph{Degeneracy.}
A graph is 3-degenerate if it has a deletion order in which each vertex has at most three remaining neighbors when removed. Delete paths from their ends. Each deleted path vertex has at most one remaining path neighbor and at most two attachments. Delete \(d\) if present, then the actions, each with at most two conflicts. This ordering witnesses 3-degeneracy.

\paragraph{Maximum degree.}
A path vertex has degree at most 4 and \(d\) has degree at most \(1+13+68=82\). Recall that \(\deg^-(u)\) is the number of arcs entering \(u\) and \(\deg^+(v)\) is the number of arcs leaving \(v\). For an action \(e=(u,v)\), the weight \(h(u)\) occurs on at most \(\deg^-(u)+1\le3\) paths attached to \(e\), counting transitions at \(u\) and a possible private path. The weight \(h(v)\) occurs on at most \(\deg^+(v)+2\le4\) paths attached to \(e\), counting transitions at \(v\), the possible reply path at \(u\), and a possible private path. The largest contribution from these paths, shown in Figure~\ref{fig:branch}(b), is
\[
 3\cdot13+4\cdot68=311.
\]
With the two lengths interchanged the bound is only \(3\cdot68+4\cdot13=256\). Reaching 311 requires \(\deg^-(u)=\deg^+(v)=2\), forcing \(u\ne s\), outdegree one at \(u\), and indegree one at \(v\). Hence there is no additional edge to \(d\) or to a conflicting action. In all other cases the path contribution is at most \(311-13\), leaving room for the at most two conflicts and the edge to \(d\).

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Proposition~\ref{prop:source} and the value identity, the winner-preserving construction proves hardness under all four restrictions simultaneously. Depth-first search uses polynomial space since each turn deletes a vertex and each level stores only the remaining set and a move index.
\end{proof}

\section{Reproducible checks}\label{sec:checks}
The program \texttt{check.py} is available at \mbox{\small\url{https://github.com/MarkSteere/Planar_Node_Kayles}}. Run \texttt{python3 check.py} with Python 3.10 or later and the standard library. The program checks Lemma~\ref{lem:paths} and both weight assignments on all labeled inputs of Proposition~\ref{prop:source} with two to five vertices and start 0. Here bipartiteness ensures planarity. We join \(d\), if present, to the first start action in lexicographic order.

\begin{center}
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
Vertices of \(G\) & Digraphs & Without \(d\) & With \(d\) & Starts & Reachable pairs & Admissible pairs\\
\midrule
2 & 1 & 2 & 0 & 2 & 4 & 4\\
3 & 7 & 6 & 8 & 14 & 1,754 & 1,746\\
4 & 99 & 84 & 114 & 198 & 579,642 & 577,098\\
5 & 1,782 & 828 & 2,736 & 3,564 & 98,211,768 & 97,761,792\\
\midrule
All & 1,889 & 920 & 2,858 & 3,778 & 98,793,168 & 98,340,640\\
\bottomrule
\end{tabular}
\end{center}

All 3,778 initial values agreed with a direct Geography solver. For Proposition~\ref{prop:identity} we count each reachable pair \((K,R)\) once per construction, retaining the identities of all surviving actions, \(d\) if present, and intact paths, even unattached ones. We ignore move order and detached fragments.

Selected vertices form an independent set, so any order works. Play the chosen actions first, then \(d\) if chosen, then cut any subset of the remaining paths. No cut affects another path. Remove duplicate pairs, since choosing \(d\) and cutting its balancing paths can sometimes produce the same pair. This also covers histories passing through inadmissible positions. The unrestricted solver uses all moves and the path recurrence, with no charge test. A separate recursion uses only zero-charge actions. All 98,340,640 admissible pairs satisfied~\eqref{eq:main}.

\newpage
\paragraph{Expanded graphs.}
A further solver receives only adjacency lists and surviving vertices. It uses closed-neighborhood deletion, memoization, and the XOR rule for disconnected components, with no path shortcut. In the first column, \(01\) means the arc \(0\to1\). The start is \(s=0\). All seven values agreed with Geography.
\begin{center}
\small
\begin{tabular}{@{}lcrcrl@{}}
\toprule
Arcs & \(h(s)\) & Vertices & \(d\) & Value & Feature\\
\midrule
\(01,12\)&4&164&No&0&Two consecutive arcs\\
\(01,02,13\)&4&165&No&2&Two exits at the start\\
\(01,12,21\)&8&218&Yes&0&Opposite arcs\\
\(01,12,23\)&4&301&No&1&Three consecutive arcs\\
\(01,12,13\)&8&302&Yes&0&Two exits after the start\\
\(01,12,23,34\)&4&328&No&0&Figure~\ref{fig:line}\\
\(01,02,32,24\)&4&465&Yes&2&Two entrances, one exit\\
\bottomrule
\end{tabular}
\end{center}

Figure~\ref{fig:line}(a)--(c) gives \(0,4,0\) at the start, after \(e_3\), and after the reply. In the last row, taking vertex 17 of the balancing path of weight 8 leaves 10. Action \(32\) then leaves 12. Taking the second vertex of the reply path at 2 restores 10. Taking the fourth vertex of the private path of weight 8 at action \(24\) instead leaves 0.

\paragraph{Formal verification.}
The registered Lax entry \texttt{lax-366914}~\cite{laxnk}, at\hfil\break\mbox{\url{https://laxarchive.org/lax-366914/}}, formalizes all seven numbered results of this paper in Lean~4. The formalization began with version~1.0 of this paper. The statements of the seven results have not changed since then. The Lax archive checked proofs of all 23 statements in the entry.

One of the 23 statements is the hardness of directed Geography used in Proposition~\ref{prop:source}. The registered entry \texttt{lax-512824}~\cite{laxgeo}, at \mbox{\url{https://laxarchive.org/lax-512824/}}, proves this statement using its own copy of the definitions. A short proof in \texttt{lax-366914} transfers the result by showing that the two definitions give the same encoding, the same graph class, and the same winner. The archive supplies a proof for each statement on which Theorem~\ref{thm:main} depends. Following these proofs leaves only Lean's three standard axioms.

The proof in \texttt{lax-512824} gives a separate reduction from a signed formula game in which the universal player chooses first. The entry \texttt{lax-783278}~\cite{laxarc} proves that this game is PSPACE-hard. The reduction adapts the variable, clause, and crossover gadgets of Lichtenstein and Sipser~\cite{ls}. The proof constructs an explicit straight-line drawing of the finished graph. To keep the total degree at most three, the construction splits each crossing center into a merge, an intermediate vertex, and a fork. The proof analyzes play directly on the finished graph.

\begingroup\rightskip=0pt plus 3em
The two entries build on the registered Lax entries \texttt{lax-68}~\cite{laxplanar}, \texttt{lax-429075}~\cite{laxcook}, \texttt{lax-434930}~\cite{laxclasses}, and \texttt{lax-783278}. The Lean proof of Lemma~\ref{lem:planar} avoids the edge contractions in Step~1. It starts from a straight-line drawing of \(G\) and extends it by subdividing edges and splitting vertices. It uses geometric lemmas adapted from Clemens Kuske's draft entry \texttt{lax-303502}~\cite{laxdirect}. The Lean sources of both entries are in the folders \texttt{planar-node-kayles} and \texttt{geography} of the repository \url{https://github.com/MarkSteere/Planar_Node_Kayles}.
\par\endgroup

\paragraph{Contributions and use of generative AI.}
Mark Steere selected the problem and initiated the investigation. An OpenAI model identified by the author as GPT-6.3 Astra generated the proposed reduction and mathematical argument. Astra wrote nearly all the Lean code in both entries, drawing on code from earlier Lax entries. OpenAI tools were also used to write and revise the manuscript, draw the figures, develop the verification code, and run the finite checks.

Claude, an AI model from Anthropic, independently checked the proof. Claude used separately written programs to test the value identity on small instances and solve seven expanded graphs. Claude also reviewed each revision of this paper, compared the Lean statements with the paper, and proposed the vertex-splitting approach used in the Lean proof of Lemma~\ref{lem:planar}.

For \texttt{lax-512824}, Claude compared the Lean hardness statement with the 1980 paper~\cite{ls}. Claude proposed the source formula game, the arrangement of the variable gadgets, and the use of a split center at each crossing. Astra designed the drawing and the program that prints the graph. The two models worked out the lemmas on play in the finished graph together. Claude tested the construction on small formulas with separately written programs and contributed Lean statements and helper proofs. Claude also wrote the short proof in \texttt{lax-366914} that transfers the Geography result. Claude compiled both entries separately. Both entries credit Mark Steere, GPT-6.3 Astra, and Claude Fable 5.2 as formalizers.

\smallskip
\noindent{\small This work is licensed under the \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International License}.}
\end{document}